\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.94in,textheight=8.66in,centering]{geometry}
\usepackage{amsmath,amssymb,mathpazo,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Spherical moments and the Nirenberg problem on the two-sphere},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\K}{\mathcal K}
\newcommand{\V}{\mathcal V}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\en}[1]{\|#1\|_{H^2}}
\newcommand{\dual}[1]{\|#1\|_{H^{-2}}}
\newcommand{\dx}{\,d\sigma}
\newcommand{\grad}{\nabla}

\newcommand{\bb}{\mathcal B}
\newcommand{\test}{\mathcal P}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Spherical moments and the Nirenberg problem]{Spherical moments and the Nirenberg problem\\ on the two-sphere}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{15 December 2026}
\thanks{\textit{AI disclosure.} GPT-6.3 Astra gave the proof. The authors revised and formalized it.}
\begin{document}
\begin{abstract}
A smooth function $K$ on the round two-sphere is the Gauss curvature
of a conformal metric if and only if, for some integer $m\ge1$ and
every $n\ge1$, an explicit polynomial $\mathcal P_{m,n}$ is nonnegative
on the moments of $K$ through degree $n$.
These polynomials are $O(3)$-invariant with rational coefficients.
For fixed $m$, the moments determine the minimum of a penalized
$H^{-2}$ curvature residual on an $H^2$ ball to order $n^{-2}$,
uniformly on bounded sets of $K$ in $L^2$.
A second criterion uses quadratic inequalities in the coefficients of
two spherical polynomials and a regularized Gauss--Bonnet integral.
For any finite family of smooth test functions and any smooth $K$,
there is a realizable curvature with the same integrals against
those functions as $K$.
\end{abstract}
\maketitle

\section{The curvature image}

Let $g_0$ be the round metric of curvature one on $\Sph$, let
$d\sigma=dA_0/(4\pi)$, and write $\av{f}=\int_{\Sph}f\dx$.
We take $\Delta=\mathrm{div}_{g_0}\grad$ and denote by $\K$ the image of
$u\mapsto e^{-2u}(1-\Delta u)$ on real $C^\infty(\Sph)$. The Nirenberg
problem asks for which smooth $K$ the equation
\[
              -\Delta u+1=K e^{2u}
\]
has a smooth solution, or equivalently, when $K$ is the Gauss curvature
of a metric $e^{2u}g_0$.

The Kazdan--Warner identity gives a classical obstruction \cite{KW}.
For nondegenerate rotationally symmetric data $K=k(\theta)$, with
$\theta$ the colatitude, solvability is equivalent to $k'$ taking both
signs on $\{k>0\}$. Xu and Yang \cite{XY} proved sufficiency and
Chen and Li \cite{CL} proved necessity. Anderson \cite{And} studied
properness and degree on stable regions of the curvature space.
Platt \cite{Platt} used verified numerics to prove that the equation
has at least five distinct solutions for the real spherical harmonic
$K=Y_{3,2}$. Our criterion allows sign changes, degenerate critical
points and solutions with nontrivial linearized kernel.

For a nonnegative integer $n$, put
\[
 \mu_n(K)=\big(\av{x^\alpha K}\big)_{\alpha\in\mathbb N_0^3,\ |\alpha|\le n},
 \qquad x=(x_1,x_2,x_3)\in\Sph.
\]
For $n\ge2$ these coordinates are redundant since $|x|^2=1$.

\begin{theorem}\label{th:main}
There are explicit polynomials $\test_{m,n}$, for positive integers
$m,n$, with rational coefficients and degree at most $4(n+1)^7$, such that for every smooth real $K$ on $\Sph$
\begin{equation}\label{eq:test}
 K\in\K \quad\Longleftrightarrow\quad
 \exists\,m\ge1\quad\forall\,n\ge1\qquad
      \test_{m,n}(\mu_n(K))\ge0 .
\end{equation}
Each polynomial is invariant under the induced action of $O(3)$ on
moment arrays. For fixed $m$, the inequalities in \eqref{eq:test}
hold for all $n$ if and only if $K$ is the Gauss curvature of a smooth
metric $w^{-2}g_0$ with $w\ge m^{-1}$ and $\|(1-\Delta)w\|_2\le m$.
\end{theorem}

To obtain \eqref{eq:poly}, we average a power of a polynomial over a
finite-dimensional $H^2$ ball and evaluate the integral by a moment
formula. This leaves only arithmetic operations on $\mu_n(K)$.
For a different use of moments in optimization on Sobolev balls,
see Henrion and Rudi \cite{HR}. In Section~\ref{sec:gb} we retain two
auxiliary functions and use Gauss--Bonnet to control the error in a
one-sided curvature inequality.

The same $m$ must work at every degree. For each $N$, even $K\equiv-1$
satisfies the first $N$ inequalities for some $m=m(N)$ by
Corollary~\ref{cor:finite}. Thus no fixed truncation decides membership in $\K$.
The high degrees in \eqref{eq:poly} also limit direct numerical evaluation.

\section{An estimate for the curvature map}\label{sec:est}

Write $w=e^{-u}$. For $w>0$, the Gauss curvature of $w^{-2}g_0$ is
\begin{equation}\label{eq:map}
 C(w)=w^2+w\Delta w-|\grad w|^2
      =w^2+\tfrac12\Delta(w^2)-2|\grad w|^2 .
\end{equation}
Since $H^2(\Sph)$ embeds into $C^{0,\alpha}(\Sph)$ for $0<\alpha<1$
and into $W^{1,4}(\Sph)$, the right side defines a continuous map
$C\colon H^2(\Sph)\to L^2(\Sph)$ for arbitrary real $w$.
Put $\en{w}=\|(1-\Delta)w\|_2$ and use the dual norm
$\dual{f}=\|(1-\Delta)^{-1}f\|_2$. All $L^p$ norms refer to $d\sigma$.
Let $\V_n$ be the span of the real spherical harmonics of degrees
at most $n$, and let $P_n$ be the $L^2$-orthogonal projection onto
$\V_n$. With $s=n+1$, the first omitted eigenvalue of $-\Delta$
is $s(s+1)$. Consequently
\begin{equation}\label{eq:tails}
 \|(I-P_n)w\|_2\le s^{-2}\en{w},\qquad
 \dual{(I-P_n)f}\le s^{-2}\|f\|_2 .
\end{equation}

\begin{lemma}\label{lem:lip}
If $\en{w},\en{v}\le m$, then
\[
 \|w\|_\infty\le 2m,\qquad \|C(w)\|_2\le10m^2,\qquad
 \dual{C(w)-C(v)}\le40m\|w-v\|_2 .
\]
\end{lemma}
\begin{proof}
The addition formula and Cauchy--Schwarz give
\[
 \|w\|_\infty^2\le\en{w}^2
   \sum_{\ell\ge0}\frac{2\ell+1}{(1+\ell(\ell+1))^2}
 \le 2\en{w}^2,
\]
since the terms for $\ell\ge1$ are bounded by
$\ell^{-2}-(\ell+1)^{-2}$. For smooth $w$, integration by parts gives
\[
 \|\grad w\|_4^4
 =-\av{w\big(|\grad w|^2\Delta w+2\grad^2w(\grad w,\grad w)\big)} .
\]
By H\"older's inequality, the absolute value is bounded by
$\|w\|_\infty\|\grad w\|_4^2(\|\Delta w\|_2+2\|\grad^2w\|_2)$.
Cancelling $\|\grad w\|_4^2$ when it is nonzero and using the
integrated Bochner identity gives
\[
 \|\grad w\|_4^2\le\|w\|_\infty
  \big(\|\Delta w\|_2+2\|\grad^2w\|_2\big)\le 6\en{w}^2.
\]
Here $\|\grad^2w\|_2^2=\|\Delta w\|_2^2-\|\grad w\|_2^2$ on the unit sphere.
Since $\|w\|_2,\|\Delta w\|_2\le m$, the three terms in the first
expression in \eqref{eq:map} have $L^2$ norms at most $2m^2,2m^2,6m^2$.

For smooth $w,h$, the linearization is
$DC(w)h=2wh+\Delta(wh)-4\grad w\cdot\grad h$.
Integration by parts against a smooth $\phi$ gives
\[
 \av{\phi\, DC(w)h}
 =\av{h\big(2w\phi+w\Delta\phi+4\grad w\cdot\grad\phi
                         +4\phi\Delta w\big)} .
\]
For $\en{\phi}\le1$ the four terms in parentheses have $L^2$ norms
bounded by $4m,2m,24m,8m$, respectively. Integrating along the segment
from $v$ to $w$ proves the estimate. Smooth approximation extends all
the bounds to $H^2$.
\end{proof}

For an integer $m\ge1$ and $K\in L^2(\Sph)$, set $a=1/m$ and
$t_+=\max(t,0)$. Define
\begin{align}
 F_m(K,w)&=\left(\dual{K-C(w)}^2+\|(a-w)_+\|_2^2\right)^{1/2},
 \nonumber\\
 d_m(K)&=\min_{\en{w}\le m}F_m(K,w).\label{eq:d}
\end{align}
Every sequence in this closed $H^2$ ball has a weakly convergent
subsequence with limit in the ball. Its projections onto each $\V_n$
converge in $L^2$, so \eqref{eq:tails} gives strong $L^2$ convergence
of the subsequence. On the ball, Lemma~\ref{lem:lip} and the
$1$-Lipschitz property of the positive part give
\begin{equation}\label{eq:lip}
 |F_m(K,w)-F_m(K,v)|\le41m\|w-v\|_2.
\end{equation}
Thus the minimum is attained. If $d_m(K)=0$, then $C(w)=K$ almost
everywhere and $w\ge a$ everywhere by continuity. Since $w\ge a>0$
and $\grad w\in L^4$, the Sobolev chain rule gives $u=-\log w\in H^2$
and
\[
 -\Delta u=\frac{\Delta w}{w}-\frac{|\grad w|^2}{w^2}
           =K e^{2u}-1 .
\]
For smooth $K$, the right side is in $C^{0,\alpha}$ for $0<\alpha<1$.
Schauder estimates and iteration give $u\in C^\infty$.
Conversely a smooth realizing factor $w\ge a$ with $\en{w}\le m$
gives $F_m(K,w)=0$. Every smooth positive factor satisfies both bounds
for some integer $m$. Thus for smooth $K$, membership in $\K$ is
equivalent to $d_m(K)=0$ for some $m$.

\section{Polynomial inequalities for spherical moments}\label{sec:poly}

Fix $m,n\ge1$ and set
\[
 s=n+1,\qquad d=s^2=\dim\V_n,\qquad N=s^4,\qquad p=2s^7.
\]
For the penalty $h(t)=(a-t)_+^2$ in \eqref{eq:d}, use the Bernstein
polynomial on $[-2m,2m]$
\begin{equation}\label{eq:bern}
 b(t)=\sum_{i=0}^N h(-2m+4mi/N)\binom Ni
      z^i(1-z)^{N-i},\qquad z=\frac{t+2m}{4m}.
\end{equation}
For $|t|\le 2m$, convexity and the Lipschitz bound $2$ on $h'$ imply
\begin{equation}\label{eq:b}
 0\le b(t)-h(t)\le4m^2/s^4,\qquad 0\le b(t)\le9m^2 .
\end{equation}
Indeed, $b(t)$ is the expectation of $h$ at a rescaled binomial
variable of mean $t$ and variance at most $4m^2/N$. The error above
the tangent line is at most the squared displacement.

Let $\nu$ be uniform probability on the ellipsoid
$\bb=\{v\in\V_n:\en{v}\le m\}$, and put
\begin{align*}
 R^2&=4096m^4+4\|P_n K\|_2^2,\\
 L(v)&=\dual{P_n(K-C(v))}^2+\av{b(v)},\\
 I&=\int_{\bb}(R^2-L(v))^p\,d\nu(v).
\end{align*}
Take the positive square root for $R$. By Lemma~\ref{lem:lip} and
\eqref{eq:b},
\[
 0\le L(v)\le(\|P_nK\|_2+10m^2)^2+9m^2
 \le 2\|P_nK\|_2^2+209m^4\le R^2 .
\]
Define
\begin{equation}\label{eq:poly}
 \raisebox{0pt}[\dimexpr\height+3.4pt\relax][\dimexpr\depth+3.4pt\relax]{$\displaystyle
 \test_{m,n}(\mu_n(K))=I-\big[(1-9/s^4)R^2\big]^p .$}
\end{equation}

\subsection*{Arithmetic of the coefficients}
For a formal array $M=(M_\alpha)_{|\alpha|\le n}$ let $\Lambda_M$
be the linear functional on polynomials of degree at most $n$ in
$\R^3$ defined by $\Lambda_M(z^\alpha)=M_\alpha$. Write
$\mathsf P_\ell$ for the Legendre polynomial with $\mathsf P_\ell(1)=1$.
The addition formula for $d\sigma$ gives
\[
 U_M(x)=\Lambda_M^z\!\left[
      \sum_{\ell=0}^n(2\ell+1)\mathsf P_\ell(x\cdot z)\right],
 \qquad U_{\mu_n(K)}=P_nK ,
\]
where $\Lambda_M^z$ acts in the variable $z$. For general $M$ use
$U_M$ in place of $P_nK$ in $R^2$ and $U_M-P_n C(v)$ in place of
$P_n(K-C(v))$ in $L(v)$. Legendre polynomials have rational coefficients, so the coefficients
of $U_M$ are rational linear forms in $M$. For $g\in O(3)$ define
$\Lambda_{gM}(p)=\Lambda_M(p\circ g)$. Then $U_{gM}=U_M\circ g^{-1}$.

The restrictions of coordinate monomials of degree at most $n$ span
$\V_n$ by harmonic decomposition. Choose a basis $f_1,\ldots,f_d$
by retaining independent columns of their $L^2$ Gram matrix.
Every entry is rational. Indeed, odd powers in
any one coordinate integrate to zero and
\[
 \av{x_1^{2i}x_2^{2j}x_3^{2k}}
  =\frac{(2i-1)!!(2j-1)!!(2k-1)!!}{(2i+2j+2k+1)!!},
 \qquad (-1)!!=1 .
\]
The spherical Laplacian of a homogeneous polynomial of degree $\ell$
is the restriction of its Euclidean Laplacian minus $\ell(\ell+1)$
times its restriction. Use
$|\grad v|^2=\tfrac12\Delta(v^2)-v\Delta v$ to compute $C(v)$.
The Gram matrix gives $P_n C(v)$ by a rational linear system.
On $\V_n$, the matrix of $1-\Delta$ in this basis is rational and
invertible, so its inverse is rational as well. Thus $L(v)$ is a
polynomial with rational coefficients in $M$ and the coordinates of $v$.

In coordinates $v=\sum t_i f_i$ put
$G_{ij}=\av{((1-\Delta)f_i)((1-\Delta)f_j)}$. For $r\ge1$ the rule
\begin{equation}\label{eq:pair}
 \int_{\bb}t_{i_1}\cdots t_{i_{2r}}\,d\nu
 =\frac{m^{2r}}{\prod_{j=1}^r(d+2j)}
   \sum_{\pi}\prod_{\{b,c\}\in\pi}(G^{-1})_{i_b i_c}
\end{equation}
sums over all pairings of the $2r$ positions. Odd moments vanish
and the constant integrates to one. To see the rule, write a standard
Gaussian as radius times uniform direction. Gaussian pairings divided
by the radial moment $d(d+2)\cdots(d+2r-2)$ give the moments of the
direction. The uniform ball contributes the radial factor $d/(d+2r)$,
and the linear change $mG^{-1/2}$ gives \eqref{eq:pair}.
Formula \eqref{eq:pair} evaluates $I$ by rational arithmetic.
Both $R^2$ and $L(v)$ have degree at most two in $M$, so
$\test_{m,n}$ has degree at most $2p=4(n+1)^7$. The change of variables
$v\mapsto v\circ g^{-1}$ preserves $\bb$ and $\nu$ and commutes with
$C$ and $P_n$. Together with the transformation law for $U_M$, this
proves invariance for every $M$.

\subsection*{Error estimate and proof of Theorem~\ref{th:main}}
Define
\[
 D_{m,n}(K)=\big(R^2-I^{1/p}\big)^{1/2}.
\]
Since $0\le R^2-L(v)\le R^2$, we have $0\le I^{1/p}\le R^2$.

\begin{proposition}\label{prop:error}
For every real $K\in L^2(\Sph)$,
\begin{equation}\label{eq:err}
 d_m(K)-\frac{\|K\|_2+10m^2}{s^2}
 \ \le\ D_{m,n}(K)\ \le\
 d_m(K)+\frac{3R}{s^2}.
\end{equation}
\end{proposition}
\begin{proof}
Since $I^{1/p}\le R^2-\min_{\bb}L$, we have
$D_{m,n}\ge\min_{\bb}\sqrt{L}$. By \eqref{eq:b} and \eqref{eq:tails},
\[
 F_m(K,v)\le\sqrt{L(v)}+s^{-2}(\|K\|_2+10m^2)
 \qquad(v\in\bb).
\]
This gives the left inequality.

Take a minimizer $w$ in \eqref{eq:d} and let $v_0=P_n w$.
Since $P_n$ commutes with $\Delta$, $\en{v_0}\le\en{w}\le m$.
With $\delta=1/(2s^2)$ the smaller ellipsoid
$(1-\delta)v_0+\delta\bb$ lies in $\bb$, has probability $\delta^d$,
and satisfies $\|v-v_0\|_2\le 2m\delta$ there.
Also $\|w-v_0\|_2\le m/s^2$. Therefore throughout the smaller ellipsoid,
\[
 \sqrt{L(v)}\le F_m(K,v)+2m/s^2
 \le d_m(K)+(82m^2+2m)/s^2=:A.
\]
Restricting the integral to this ellipsoid gives
$I\ge\delta^d(R^2-A^2)_+^p$. Hence
\[
 D_{m,n}^2\le A^2+R^2(1-\delta^{d/p})
 \le A^2+R^2/s^4,
\]
since
\[
 1-\delta^{d/p}\le\frac{\log(2s^2)}{2s^5}\le s^{-4}
 \qquad (s\ge2).
\]
Taking square roots gives $D_{m,n}\le A+R/s^2$. Since
$82m^2+2m\le84m^2\le2R$, this is the upper bound in \eqref{eq:err}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Since $s\ge2$, we have $1-9/s^4>0$. Taking the positive $p$th root
on both sides of $I\ge[(1-9/s^4)R^2]^p$ gives the equivalent inequality
$D_{m,n}\le3R/s^2$. If $d_m(K)=0$, \eqref{eq:err} gives this bound
for every $n$.
Conversely, if it holds for an unbounded set of levels at the same $m$,
the left inequality in \eqref{eq:err} gives $d_m(K)=0$, since
$R^2\le4096m^4+4\|K\|_2^2$. The assertion now follows from
Section~\ref{sec:est}.
\end{proof}

\begin{corollary}
For fixed $m$, the optimal worst-case error in estimating $d_m(K)$
from $\mu_n(K)$ on $\{K\in C^\infty(\Sph):\|K\|_2\le10m^2+2\}$
is of order $n^{-2}$.
\end{corollary}
\begin{proof}
The upper bound follows from \eqref{eq:err}. Let $Y$ be a real spherical
harmonic of degree $s=n+1$ with $\|Y\|_2=1$. Set $K_0=1$ and
$K_1=1+(10m^2+1)Y$. Orthogonality gives $\mu_n(K_0)=\mu_n(K_1)$ and
$\|K_1\|_2^2=1+(10m^2+1)^2<(10m^2+2)^2$. Taking $w=1$ gives
$d_m(K_0)=0$. For $\en{w}\le m$, Lemma~\ref{lem:lip} gives
\[
 \av{(K_1-C(w))Y}\ge1,\qquad
 \dual{K_1-C(w)}\ge\frac{1}{\en{Y}}=\frac{1}{1+s(s+1)} .
\]
Every estimator takes the same value on these data. By the triangle
inequality its larger absolute error is at least $1/[2(1+s(s+1))]$.
\end{proof}

\section{A quadratic criterion from Gauss--Bonnet}\label{sec:gb}

With $y=w^2$, the Gauss--Bonnet identity reads $\av{K/y}=1$ for
a realizing metric $y^{-1}g_0$. We regularize this integral to control
the error in a one-sided curvature inequality.

For each positive integer $q$ define the averaging operator
\[
 T_q f(x)=(q+1)\int_{\Sph}\left(\frac{1+x\cdot z}{2}\right)^q
                    f(z)\,d\sigma(z).
\]
The kernel is nonnegative and symmetric. Its integral in $z$ is
$(q+1)\int_0^1 t^q\,dt=1$, so $T_q1=1$ and $\av{T_q f}=\av{f}$.
The operator $T_q$ has range in $\V_q$ and commutes with $\Delta$
by rotational invariance.
For smooth $y>0$ write
\[
 A(y)=y+\tfrac12\Delta y-\frac{|\grad y|^2}{2y}=C(\sqrt y).
\]

\begin{lemma}\label{lem:smooth}
For smooth $y>0$, $A(T_qy)\ge T_q A(y)$. Moreover
$\|T_q f-f\|_\infty=O(q^{-1})$ uniformly on bounded subsets of $C^2$.
\end{lemma}
\begin{proof}
At $x$ in a unit tangent direction $v$, differentiate along rotations
with axis $x\times v$ and angular speed one. Moving the rotation to the
argument of $y$ in the integral shows $|\grad T_q y|\le T_q|\grad y|$,
since the speed at each $z$ is at most one. Weighted Cauchy--Schwarz
gives $|\grad T_qy|^2\le(T_q y)T_q(|\grad y|^2/y)$, as required.
Expand $f(z)$ along a minimizing geodesic from $x$ to $z$.
The linear term averages to zero by rotational symmetry, and the
remainder is bounded by $\tfrac12\|\grad^2f\|_\infty d_{g_0}(x,z)^2$.
Since $d_{g_0}(x,z)\le(\pi/2)|x-z|$ and
\[
 T_q(|x-\cdot|^2)(x)=4(q+1)\int_0^1(1-t)t^q\,dt=\frac4{q+2},
\]
the asserted estimate follows.
\end{proof}

\begin{theorem}\label{th:gb}
For $j=1,2,\ldots$ set $q=j^2$, $\epsilon=1/j$ and $K_j=T_qK$.
A smooth $K$ belongs to $\K$ if and only if there exists one
positive integer $B$ such that for every $j$ there are real
$y,r\in\V_q$ satisfying
\begin{align}
 &y>0,\qquad \av{y}\le B,\qquad
 2y(y-K_j)+y\Delta y-|\grad y|^2\ge0,\label{eq:super}\\
 &|1-(y+\epsilon)r|\le B\epsilon^2,\qquad
       \av{K_jr}\ge1-B\epsilon .\label{eq:saturation}
\end{align}
The function inequalities hold pointwise on $\Sph$. For each fixed
$B$ and $j$, existence of such $y,r$ is a semialgebraic condition
on $\mu_q(K)$.
\end{theorem}

\begin{proof}
Suppose $K=A(y_0)$ with $y_0>0$ smooth. Choose $y=T_qy_0$ and
$r=T_q((y_0+\epsilon)^{-1})$. Lemma~\ref{lem:smooth} gives
\eqref{eq:super} for $B\ge\av{y_0}$. Since $\min y_0>0$, the functions
$(y_0+\epsilon)^{-1}$ are uniformly bounded in $C^2$. By
Lemma~\ref{lem:smooth} and $q^{-1}=\epsilon^2$,
\[
 \|y-y_0\|_\infty+\|r-(y_0+\epsilon)^{-1}\|_\infty+
 \|K_j-K\|_\infty=O(\epsilon^2).
\]
Hence $1-(y+\epsilon)r=O(\epsilon^2)$ uniformly and
$r=y_0^{-1}+O(\epsilon)$. Integrating
$K/y_0=1+\tfrac12\Delta\log y_0$ gives
$\av{K_jr}=\av{K/y_0}+O(\epsilon)=1+O(\epsilon)$.
Choosing $B$ larger than the uniform constants gives
\eqref{eq:saturation} for all $j$.

Conversely, for one fixed $B$, let $y_j,r_j$ satisfy
\eqref{eq:super}--\eqref{eq:saturation} and write $\epsilon=1/j$,
$b_j=y_j+\epsilon$, $w_j=\sqrt{y_j}$ and $E_j=A(y_j)-K_j\ge0$.
Since $b_j\ge\epsilon$, \eqref{eq:saturation} gives
$\|r_j-b_j^{-1}\|_\infty\le B\epsilon$. Using
$\|K_j\|_\infty\le\|K\|_\infty$, we obtain
\[
 \av{K_j/b_j}\ge1-C_0\epsilon,\qquad
 C_0=B(1+\|K\|_\infty).
\]
Substituting $\tfrac12\Delta y_j=A(y_j)-y_j+|\grad y_j|^2/(2y_j)$
into $\tfrac12\Delta\log b_j$ and using
$|\grad y_j|^2=4y_j|\grad w_j|^2$ gives
\begin{equation}\label{eq:reg}
 \tfrac12\Delta\log b_j
 = K_j/b_j-1+
 \underbrace{\frac{E_j}{b_j}+\frac{\epsilon}{b_j}
  +\frac{2\epsilon|\grad w_j|^2}{b_j^2}}_{G_j}.
\end{equation}
Every term of $G_j$ is nonnegative, and integration gives
$\av{G_j}\le C_0\epsilon$. In particular $f_j=b_j^{-1/2}$ satisfies
\[
 \av{f_j^2}\le C_0,\qquad
 |\grad f_j|^2=\frac{y_j|\grad w_j|^2}{b_j^3}
           \le\frac{|\grad w_j|^2}{b_j^2},\qquad
 \av{|\grad f_j|^2}\le C_0/2 .
\]
Thus $(f_j)$ is bounded in $H^1$. By the Rellich compactness theorem
in dimension two, a subsequence converges to $f$ in $L^4$ and almost
everywhere. Fatou's lemma gives $\av{f^{-2}}\le B+1$ since
$\av{f_j^{-2}}=\av{b_j}\le B+1$, so $f>0$ almost everywhere.

The bound $|\log t|^2\le t^2+t^{-2}$ for $t>0$ gives a uniform $L^2$
bound on $\log f_j$. Hence $u=\log f\in L^2$ by Fatou's lemma and
$\log f_j\to u$ in $L^1$ by Vitali's convergence theorem.
Now $\tfrac12\log b_j=-\log f_j$, $\|G_j\|_1\le C_0\epsilon$ and
$K_j\to K$ uniformly. Since $f_j^2\to f^2$ in $L^2$, we have
$K_j/b_j=K_j f_j^2\to K f^2$ in $L^2$.
Passing to the limit in \eqref{eq:reg} in distributions gives
\[
                    -\Delta u=K f^2-1=K e^{2u}-1 .
\]
The right side lies in $L^2$, so $u\in H^2$ by elliptic regularity.
Schauder estimates give a smooth solution as in Section~\ref{sec:est}.

Finally $K_j$ is a polynomial in $x$ with coefficients linear in
$\mu_q(K)$. Spherical integration of polynomials uses the rational
rule of Section~\ref{sec:poly}. Before elimination the constraints
have degree at most two in the coefficients of $y,r$. The pointwise
conditions quantify over $x_1^2+x_2^2+x_3^2=1$, and the coefficients
of $y,r$ are existentially quantified. The Tarski--Seidenberg theorem
gives the stated semialgebraicity.
\end{proof}

\section{Weak limits of curvatures and finite moment interpolation}\label{sec:weak}

Under uniform convergence of the inverse conformal factors, the
Dirichlet term in \eqref{eq:map} can produce a nonnegative defect
$C(w)-K$. Every smooth defect of this sign occurs, even with exact
agreement against a prescribed finite family of test functions.

\begin{theorem}\label{th:weak}
Let $w>0$ and $K$ be smooth on $\Sph$. The following are equivalent.
\begin{enumerate}
\item $K\le C(w)$ pointwise.
\item There exist smooth $w_i>0$ converging uniformly to $w$, bounded
in $W^{1,\infty}$, such that $C(w_i)\to K$ in distributions.
\end{enumerate}
For any prescribed sequence $\phi_1,\phi_2,\ldots$ of real smooth
functions the factors in (2) may be chosen so that
\begin{equation}\label{eq:exact}
   \av{\phi_j C(w_i)}=\av{\phi_j K}\qquad(1\le j\le i).
\end{equation}
\end{theorem}

\begin{proof}
Uniform convergence and the gradient bound give weak $H^1$ convergence.
For each nonnegative smooth $\phi$, \eqref{eq:map} gives
\[
 \av{\phi C(w_i)}
 =\av{(\phi+\tfrac12\Delta\phi)w_i^2}
    -2\av{\phi|\grad w_i|^2}.
\]
Since $\sqrt{\phi}\,\grad w_i\rightharpoonup\sqrt{\phi}\,\grad w$
in $L^2$, lower semicontinuity gives $\av{\phi K}\le\av{\phi C(w)}$.
Smoothness gives (1) pointwise.

First suppose $K<C(w)$ everywhere. Fix a finite-dimensional space $V$
of smooth test functions, and let $P_V$ be the $L^2$-orthogonal
projection onto $V$. By equivalence of norms on $V$, choose a closed
$L^2$ ball $B_r\subset V$ centered at zero, of radius $r>0$, such that
$\|b\|_\infty\le\min\{1,\tfrac12\min_{\Sph}(C(w)-K)\}$
for $b\in B_r$. Set
\[
 a_b=\sqrt{(C(w)-K-b)/2},\qquad
 w_{N,b}=w+N^{-1}a_b\sum_{\ell=1}^3\cos(Nx_\ell).
\]
For large $N$ these factors are positive uniformly in $b\in B_r$.
For each $\phi\in C^\infty(\Sph)$,
\begin{equation}\label{eq:osc}
 \sup_{b\in B_r}
 \left|\av{\phi\big(C(w_{N,b})-K-b\big)}\right|\longrightarrow0 .
\end{equation}
Indeed $w_{N,b}^2\to w^2$ uniformly and
\[
 \grad w_{N,b}=\grad w-a_b\sum_{\ell=1}^3
     \sin(Nx_\ell)\grad x_\ell+O(N^{-1}).
\]
After expanding the square, the nonconstant trigonometric terms
have phases $N\xi\cdot x$ with $\xi=e_\ell,2e_\ell$ or $e_\ell\pm e_k$
for $\ell\ne k$, where $e_\ell$ are the coordinate vectors.
Rotating $\xi$ to the polar axis and applying the Riemann--Lebesgue
lemma in the height variable shows that each such integral tends
to zero. The amplitudes depend continuously on $b\in B_r$ in $L^1$.
A finite $L^1$ net therefore gives uniform convergence, since the
trigonometric factors are bounded by one. The extra nonoscillatory
term in $|\grad w_{N,b}|^2$ is
$\tfrac12 a_b^2\sum_\ell(1-x_\ell^2)=a_b^2$. Thus \eqref{eq:map}
gives the limit $C(w)-2a_b^2=K+b$ in \eqref{eq:osc}.

Applying \eqref{eq:osc} to an orthonormal basis of $V$ gives
\[
 \sup_{b\in B_r}\|b-P_V(C(w_{N,b})-K)\|_2\longrightarrow0 .
\]
Thus $b\mapsto b-P_V(C(w_{N,b})-K)$ maps $B_r$ continuously into
itself for large $N$. Given $\eta>0$, choose $N$ so large that also
$\|w_{N,b}-w\|_\infty<\eta$ and $N^{-1}\|\grad a_b\|_\infty\le1$
on $B_r$. This is possible since $b\mapsto a_b$ is continuous into
$C^1$ on the compact ball. Brouwer's fixed point theorem gives
$b\in B_r$ with $P_V(C(w_{N,b})-K)=0$. At that point
\[
 \|\grad w_{N,b}\|_\infty\le
 \|\grad w\|_\infty+3+3\sqrt{(\|C(w)-K\|_\infty+1)/2},
\]
independently of $V$ and $\eta$.

For the case $K\le C(w)$, put $u=-\log w$.
The operator $L=-\Delta-2C(w)e^{2u}$ has first eigenvalue
$\lambda\le-2$, since the Rayleigh quotient of $1$ is
$-2\av{C(w)e^{2u}}=-2$ by Gauss--Bonnet. Let $\psi>0$ be a first
eigenfunction. The derivative of $u\mapsto e^{-2u}(1-\Delta u)$
at $u$ is $e^{-2u}L$. Since $\min_{\Sph}e^{-2u}\psi>0$, we obtain
\[
 C(we^{t\psi})=C(w)-t e^{-2u}\lambda\psi+O(t^2)> C(w)
\]
uniformly for small $t>0$. Choose $t_i\downarrow0$ in this range
and apply the strict case with base $we^{t_i\psi}$ and
$V=\V_i+\mathrm{span}\{\phi_1,\ldots,\phi_i\}$, taking the uniform
perturbation smaller than $1/i$. Since $we^{t_i\psi}\to w$ smoothly,
the resulting $w_i$ converge uniformly to $w$ and are bounded in
$W^{1,\infty}$. They satisfy \eqref{eq:exact}. By \eqref{eq:map} and
agreement on $\V_i$, for any smooth $\phi$ we have
\[
 \left|\av{\phi(C(w_i)-K)}\right|
 =\left|\av{(\phi-P_i\phi)(C(w_i)-K)}\right|
 \le C_*\|\phi-P_i\phi\|_{C^2}\longrightarrow0 ,
\]
where $C_*$ is independent of $i$ and $\phi$. The limit follows from
convergence of the spherical harmonic expansion of a smooth function
in $C^2$.
\end{proof}

\begin{corollary}\label{cor:finite}
Let $K,\phi_1,\ldots,\phi_M$ be smooth real functions on $\Sph$.
For every $c>0$ with $c^2>\max_{\Sph} K$ and every $\eta>0$, there
exists a smooth $w_\eta>0$ such that
\[
 \|w_\eta-c\|_\infty<\eta,\qquad
 \av{\phi_j C(w_\eta)}=\av{\phi_j K}\quad (1\le j\le M).
\]
\end{corollary}
\begin{proof}
Since $C(c)=c^2>K$, the strict case in the proof of
Theorem~\ref{th:weak} applies with $w=c$ and
$V=\mathrm{span}\{\phi_1,\ldots,\phi_M\}$.
\end{proof}

Take $K\equiv-1$, which Gauss--Bonnet excludes from $\K$.
For each $N$, Corollary~\ref{cor:finite} applied to a basis of $\V_N$
gives $\widetilde K_N\in\K$ with $\mu_N(\widetilde K_N)=\mu_N(K)$.
The bound $m$ supplied by Theorem~\ref{th:main} for $\widetilde K_N$
therefore gives $\test_{m,n}(\mu_n(K))\ge0$ for every $n\le N$.
No single $m$ works for all $N$. The Dirichlet term in \eqref{eq:map}
accounts for the defect in \eqref{eq:osc}. In Theorem~\ref{th:gb} the
regularized Gauss--Bonnet integral gives $\|G_j\|_1\le C_0/j$.

\section{Examples and an obstruction}\label{sec:ex}

For $K\equiv c>0$, the pair $y=c$, $r=(c+\epsilon)^{-1}$ satisfies
\eqref{eq:super}--\eqref{eq:saturation} at every $j$ if
$B\ge\max\{c,1/c\}$. For $K\equiv-1$ and $j>B$, \eqref{eq:saturation}
forces $r>0$ and $\av{-r}>0$, a contradiction.

Write $x,y,z$ for the coordinate functions and put $X=\grad z$.
For a solution, the area density $\rho=e^{2u}$ relative to $g_0$
satisfies $\av{K\rho}=1$. The Kazdan--Warner identity \cite{KW}
and its extension by Bourguignon and Ezin \cite{BE} give
$\av{\rho Y(K)}=0$ for every conformal Killing field $Y$, in
particular for $Y=X$. The curvature equation also gives
\[
  (\Delta-2)\rho=4\rho|\grad u|^2-2K\rho^2.
\]
Thus if some nonzero smooth $h\ge0$ supported in $\{K<0\}$ satisfies
\begin{equation}\label{eq:mult}
 X(K)\ge(\Delta-2)h,
\end{equation}
then $K\notin\K$. Indeed, integrating against $\rho$ would give
$0=\av{\rho X(K)}\ge\av{h(\Delta-2)\rho}>0$, since
$(\Delta-2)\rho>0$ on the support of $h$.

Chen and Li \cite{CLkw} and Han and Li \cite{HL} showed that the
Kazdan--Warner conditions are insufficient for sign-changing and positive
data, respectively. The next example uses the multiplier in \eqref{eq:mult}.

\begin{proposition}
There are smooth sign-changing $K$ satisfying \eqref{eq:mult} for
such an $h$, yet admitting a smooth positive weight $\rho_0$ with
\[
 \av{K\rho_0}=1,\qquad \av{\rho_0 Y(K)}=0
 \quad\text{for every conformal Killing field }Y\text{ on }\Sph .
\]
\end{proposition}
\begin{proof}
Take a nonnegative $\varphi\in C^\infty_c((-1,1))$ with
$\varphi''(0)=-2$ and extend it by zero to $\R$. For small $\delta>0$ set
$h(z)=\delta^2\varphi(z/\delta)$ and define
\begin{align*}
 F(z)&=\int_{-1}^z\frac{(1-t^2)h''(t)-2th'(t)-2h(t)}{1-t^2}\,dt,\\
 K&=z-\tfrac12+\tfrac18(x^2-y^2)+F(z).
\end{align*}
The integrand is extended by zero at the endpoints. It is uniformly
bounded and supported in $|t|<\delta$, so $F=O(\delta)$. Hence $K<0$
on the support of $h$ and $K>0$ near the north pole. We have
\[
 X(K)-(\Delta-2)h
    =1-z^2-\tfrac14 z(x^2-y^2)\ge\tfrac34(1-z^2).
\]
At the equator $h''(0)=-2$, so
$X(K)=-1-2\delta^2\varphi(0)<0$. On a punctured cap about the north
pole, $h=0$ and $X(K)>0$.

For weights depending only on $z$, the independent reflections in $x$
and $y$ preserve $K$ and the weight. A basis of conformal Killing fields
consists of $\grad x_i$ for $1\le i\le3$ and $x_i\grad x_j-x_j\grad x_i$
for $1\le i<j\le3$. Averaging over the reflection group sends every
basis field except $X$ to zero, so only the $X(K)$ moment remains.
Choose a nonnegative smooth axial bump $b$ of integral one in a band
where $X(K)<0$. Let $a_i$ be nonnegative smooth axial bumps of integral
one supported on shrinking caps about the north pole. Then
$\av{a_i X(K)}\to0$ through positive values and $\av{a_iK}$ tends
to the positive value at the pole. For large $i$ take $\eta_i>0$
tending to zero so small that $\av{(a_i+\eta_i)X(K)}>0$. Put
\[
 \beta_i=-\frac{\av{(a_i+\eta_i)X(K)}}{\av{bX(K)}},\qquad
 \rho_i=a_i+\eta_i+\beta_i b .
\]
Then $\beta_i>0$, $\beta_i\to0$, $\rho_i>0$ and $\av{\rho_i X(K)}=0$.
Since $\av{K\rho_i}\to K(0,0,1)>0$, the weight
$\rho_0=\rho_i/\av{K\rho_i}$ has the required properties for large $i$.
\end{proof}

\end{document}